\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm,top=27mm,bottom=27mm,headheight=15pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{accent}{HTML}{14555A}
\definecolor{ink}{HTML}{152E39}
\definecolor{slate}{HTML}{50606C}
\definecolor{neutral}{HTML}{EFF2F4}
\definecolor{past}{HTML}{DAEBEB}
\definecolor{future}{HTML}{EAF4F3}
\def\PaperAuthors{Chenhao Yao}
\def\PaperAffiliation{}
\def\PaperContact{}
\title{Subpolynomial Bounds for the Divisibility of Harmonic Numerators by Primes}
\author{\PaperAuthors}
\date{}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Subpolynomial Bounds for the Divisibility of Harmonic Numerators by Primes},pdfauthor={\PaperAuthors},
  pdfsubject={Number theory},pdfkeywords={harmonic numbers, prime divisibility, p-adic valuation, conditional entropy}}
\newcommand{\running}[1]{\markboth{\thesection\enspace #1}{}}
\newcommand{\term}[1]{\textit{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newenvironment{proof}[1][Proof]
  {\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
  {\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}\par\smallskip}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\color{ink}\fontsize{19}{23}\selectfont\bfseries
  Subpolynomial Bounds for the Divisibility\\[2pt]
  of Harmonic Numerators by Primes\par}
  \ifx\PaperAuthors\empty\else
    \vspace{5pt}{\large Contributor: \PaperAuthors\par}
    \vspace{2pt}{\small\color{slate}Primarily AI-generated text\quad$\cdot$\quad
    Human understanding: None\quad$\cdot$\quad
    \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
    \ifx\PaperAffiliation\empty\else
      \vspace{2pt}{\small\PaperAffiliation\par}
    \fi
    \ifx\PaperContact\empty\else
      \vspace{2pt}{\small\PaperContact\par}
    \fi
  \fi
\end{center}
\begin{abstract}
Write the harmonic number $H_n$ as $u_n/d_n$ in lowest terms. For every fixed
prime $p$, we prove that any interval of $L$ consecutive nonnegative integers
contains at most $\exp(C_p\log(2L)/\log\log(16L))$ indices $n$ for which $p$
divides $u_n$. In particular, the count is $o(L^\varepsilon)$ for every
$\varepsilon>0$, uniformly in the starting point. We obtain this estimate from
a bound uniform in the prime, the length of a base-$p$ digit block and its
prefix. The proof uses $p$-adic interpolation to recover digits of a common
prefix from two continuations. Conditional sampling on a finite tree converts
this restriction into an entropy inequality. Two sums over integer scales
control the information terms and the correction for coincident continuations.
We obtain the same rate for the number of indices for which a fixed positive
integer fails to divide $d_n$. The main results have been formalized in Lean 4
with Mathlib.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write the ordinary harmonic numbers in lowest terms as
\[
 H_n=\sum_{j=1}^n\frac1j=\frac{u_n}{d_n},\qquad
 d_n>0,\quad \gcd(u_n,d_n)=1,\quad H_0=\frac01 .
\]
For a prime $p$ put $J_p=\{n\ge1:p\mid u_n\}$. Eswarathasan and Levine
\cite{EL} conjectured that $J_p$ is finite for every prime $p$. We give
a quantitative bound on how many elements of $J_p$ can occur in a
prescribed number of consecutive integers, however far out the interval
is placed.

\subsection{Main results}
We call $n$ \term{admissible} if $p\mid u_n$, so the set of admissible
indices is $J_p\cup\{0\}$. Indices, prefixes and interval starting points
are nonnegative integers. Lengths are positive integers. We use natural
logarithms and put $\log_p x=\log x/\log p$.
For $b,d\ge0$ define
\[
 T_p(b,d)=\#\{0\le w<p^d:p\mid u_{p^db+w}\},\qquad
 M_p(d)=\max_{b\ge0}T_p(b,d).
\]
The $p^d$ possible suffixes complete the prefix $b$ to an index in
$[p^db,p^d(b+1))$. The maximum is attained since the values of the
count form a nonempty subset of $\{0,\ldots,p^d\}$. The block with $b=0$
contains the admissible index $0$, so $M_p(d)\ge1$.

\begin{theorem}[Uniform prefix bound]\label{thm:prefix}
For every prime $p$ and every integer $d\ge1$,
\begin{equation}\label{eq:prefix}
 \boxed{\ \log_p M_p(d)\le409d\min\!\left\{1,\frac{\log(2p)}{\log(2d)}\right\}.\ }
\end{equation}
In particular, every prefix $b$, including one with no admissible
completion, satisfies
\[
 T_p(b,d)\le p^{409d\min\{1,\,\log(2p)/\log(2d)\}} .
\]
\end{theorem}

\begin{theorem}[Translated intervals]\label{thm:interval}
For each prime $p$ there is a constant $C_p>0$ such that for all $L\ge1$,
with $a=\lfloor\log_p L\rfloor$ and $\rho(L)=\log(2L)/\log\log(16L)$,
\begin{equation}\label{eq:interval}
 \sup_{A\ge0}\#\{A\le n<A+L:p\mid u_n\}
 \le(p+1)M_p(a)\le\exp\!\big(C_p\rho(L)\big).
\end{equation}
\end{theorem}

\begin{corollary}[Denominators and positive powers]\label{cor:den}
For each positive integer $q$ there is a constant $C'_q>0$ such that
for all $L\ge1$,
\[
 \sup_{A\ge0}\#\{A\le n<A+L:q\nmid d_n\}\le\exp\!\big(C'_q\rho(L)\big).
\]
For fixed $p$ and $q$, each of the two suprema in
Theorem~\ref{thm:interval} and this corollary is $o(L^\varepsilon)$ as
$L\to\infty$, for every $\varepsilon>0$.
\end{corollary}

We give explicit choices of $C_p$ and $C'_q$ in
Sections~\ref{sec:rate} and~\ref{sec:den}. Theorem~\ref{thm:prefix}
retains the dependence on $p$. For fixed $p$ it gives
$\log_p M_p(d)=O_p(d/\log d)$ as $d\to\infty$.
These estimates leave open the finiteness of $J_p$.

\subsection{Earlier estimates and the role of the starting point}
Boyd \cite{Boyd} developed a $p$-adic algorithm for computing the
tree of admissible indices and proposed a probabilistic model for
its branching. Carofiglio, Cherubini and Gambini
\cite[Theorem~1.4(i)]{CCG} established by computation that $J_p$ is
finite for $p\le16843$, with the possible exception of $1381$.
Whenever finiteness is known, $|J_p|+1$ bounds the count in every
interval. Our estimates apply without a prior bound on the depth of the tree.

For $x\ge1$ let $J_p(x)=|J_p\cap[1,x]|$. Sanna
\cite[Theorem~1.1]{Sanna} proved that $J_p(x)<129p^{2/3}x^{0.765}$.
Wu and Chen \cite[Theorem~1.1]{WC17} proved
\[
 J_p(x)\le 3x^{2/3+1/(25\log p)}.
\]
Altunta\c{s} obtained related estimates for generalized harmonic numbers
\cite[Theorem~A]{Alt23} and for differences of harmonic numbers
\cite[Theorem~A]{Alt24}. Carofiglio, De Filpo and Gambini
\cite[Theorems~2.5 and 2.6]{CDG} studied the valuations along sequences
of the form $H_{p^mn}$.

The short-interval estimates in \cite[Lemma~2.2]{Sanna} and
\cite[Lemmas~2.2--2.4]{WC17} are already uniform in the starting point
for intervals of span less than $p$. We spell out a consequence for
longer intervals to identify the change in exponent.
For $p\ge5$, put $B_p=(9/8)^{1/3}(p-1)^{2/3}$. By
\cite[Lemma~2.4]{WC17}, each interval $[pm,pm+p-1]$ with $m\ge1$
contains at most $B_p$ admissible indices. Every ancestor of an
admissible index is admissible (Section~\ref{sec:ancestor}).
Hence a positive prefix has at most $B_p^d$ admissible completions.
For the zero prefix, every first nonzero digit lies in $[1,p-1]$.
Applying \cite[Lemma~2.4]{WC17} with $x=1$ and $y=p-1$ to the
containing interval $[1,p]$ gives at most $B_p$ choices, since
$8/3\le p-1<p$ for $p\ge5$. Grouping by
the number of significant digits and including zero gives
$M_p(d)\le 1+B_p+\cdots+B_p^d\le2B_p^d$, since $B_p\ge2$.
At most two aligned blocks of length $p^{\lceil\log_p L\rceil}$ cover
any interval of length $L$. The resulting bound is
$4B_p L^{\log_p B_p}$, with a fixed positive exponent. The exponent
implicit in \eqref{eq:interval} tends to zero for each fixed $p$.

For a fixed integer $q\ge2$, Wu and Chen
\cite[Theorem~1.2 and Lemma~2.1]{WC18} bounded the number of
$n\in[1,x]$ with $q\nmid d_n$ by
$4q^{1/3}x^{2/3+1/(25\log r)}$, where $r$ is the least prime factor
of $q$. Their prime-power criterion, recalled in
\eqref{eq:dencrit}, transfers our estimate to the denominator problem.
For a related use of subdivision into $p$-adic blocks for signed sums,
see Yang \cite[Lemma~2.2]{Yang}.

\subsection{Outline of the proof}
A bound on the number of children of a single vertex incurs the same
factor at every level. Instead we ask how much of the common prefix
of two paths is determined by their next $s$ digits. Sections~\ref{sec:arith}
and~\ref{sec:loss} give a residue-class bound by interpolation and
control the total number of missing digits, with weights $1/(s(s-1))$,
as $s$ varies for a fixed pair of paths.

In Sections~\ref{sec:tree} and~\ref{sec:recovery} we sample a second
leaf uniformly among those sharing a specified prefix with a first
leaf. The sampling rule is the same at every scale that starts at this
boundary. A comparison of conditional information with the cost of
describing two adjacent words gives a signed correction when the two
continuations agree. Section~\ref{sec:drift} bounds the sum of these
corrections by moving the boundary. Section~\ref{sec:sum} then pairs
adjacent integer scales in two different ways. The left side accumulates
a factor of order $\log d$, whereas the terms on the right admit bounds
without this factor. Appendix~\ref{sec:lean} describes the accompanying
Lean formalization.

\section{Recovering a common prefix by interpolation}\label{sec:arith}
\running{Arithmetic recovery}

\subsection{Denominators and ancestors}\label{sec:ancestor}
Write $v_p$ for the valuation on $\mathbb Q$ normalized by $v_p(p)=1$,
with $v_p(0)=+\infty$. A rational number is $p$-integral if its
valuation is nonnegative. For rational $a,b$, the notation
$a\equiv b\pmod{p^h}$ means $v_p(a-b)\ge h$.
Since the fractions are reduced,
\[
 p\mid u_n\ \Longleftrightarrow\ v_p(H_n)\ge1 .
\]
We recall the prime-power criterion of Wu and Chen
\cite[Lemma~2.1]{WC18}, including the endpoint $n=0$.
Let $j\ge1$. In $p^jH_n$, the terms with denominator divisible by
$p^j$ in the original sum contribute exactly $H_{\lfloor n/p^j\rfloor}$.
Every other term has valuation at least one after multiplication by $p^j$.
Thus
\[
 p^jH_n-H_{\lfloor n/p^j\rfloor}\equiv0\pmod p.
\]
For $n>0$ we have $v_p(p^jH_n)=j+v_p(u_n)-v_p(d_n)$.
If $p\mid d_n$ then $v_p(u_n)=0$. Otherwise this valuation of
$p^jH_n$ is at least $j$. Since two rational numbers congruent
modulo $p$ have valuation at least one simultaneously, we obtain
\begin{equation}\label{eq:dencrit}
 p^j\nmid d_n\ \Longleftrightarrow\ v_p(p^jH_n)\ge1
 \ \Longleftrightarrow\ p\mid u_{\lfloor n/p^j\rfloor}.
\end{equation}
All three conditions hold at $n=0$ as well. If $n$ is admissible
then $p\nmid d_n$, so every prefix $\lfloor n/p^j\rfloor$ is
admissible. For $p=2$ the leading nonzero digit of a positive index
would give the inadmissible prefix $1$. Thus $M_2(d)=1$ for every $d$.
Whenever we have two distinct admissible indices we may assume $p\ge3$.

\subsection{The first and last moments}\label{sec:mom}
Suppose that $p^DX+V$ and $p^DX+U$ are admissible, where $X\ge0$,
$D\ge1$ and $0\le V<U<p^D$ are integers. Suppose also that
\[
 \lfloor V/p^{D-1}\rfloor<\lfloor U/p^{D-1}\rfloor .
\]
In a common base-$p$ representation, padded on the left by zeros if
necessary, $X$ is the prefix ending just before the first differing
digit. For integers $i\ge1$ set
\[
 \xi_j=\frac{p^{D-1}}j,\qquad
 F_i(z)=\sum_{V<j\le U}\left(\frac{\xi_j}{1+pz\xi_j}\right)^i,\qquad
 \nu_i=v_p(F_i(X))\quad(i\ge1).
\]
For $V<j\le U$ we have $j<p^D$, so $\xi_j$ is $p$-integral and
$1+pz\xi_j$ is a $p$-adic unit at every integer $z$. In particular
all the moments are $p$-integral. Evaluating the first moment at $X$ gives
\[
 F_1(X)=p^{D-1}\big(H_{p^DX+U}-H_{p^DX+V}\big),\qquad \nu_1\ge D .
\]
The inequality follows from the admissibility of both endpoints.
In $F_{p-1}(X)$ only terms with $p^{D-1}\mid j$ survive modulo $p$.
Each contributes one by Fermat's little theorem. Their number is the
difference between the two leading digits,
which lies between $1$ and $p-1$. Hence $\nu_{p-1}=0$.
Finally the derivative of $\xi_j/(1+pz\xi_j)$ is $-p$ times its square,
so termwise differentiation gives $F_i'(z)=-ipF_{i+1}(z)$.

\subsection{A polynomial determined by the visible digits}\label{sec:poly}
Fix $1\le t\le D$ and $i\ge1$. In this subsection and in the
residue-class estimate below we allow $0\le V\le U<p^D$ without
requiring distinct first digits. When $V=U$ the moments are empty
sums. The data visible in the first $t$ digits of the two suffixes are
\[
 l=\lfloor V/p^{D-t}\rfloor,\qquad h=\lfloor U/p^{D-t}\rfloor .
\]
If $p^{D-t}\nmid j$ then $v_p(\xi_j)\ge t$. Omitting this term
from $F_i$ causes errors of valuation at least $it$ in the value and
at least $1+(i+1)t$ in the derivative, by the derivative identity.
For $t=D$ nothing is omitted. The retained indices are precisely
$j=p^{D-t}a$ with $l<a\le h$, for which $\xi_j=p^{t-1}/a$.
In particular the coefficients needed below are independent of $D$
once $p,t,l,h$ are given.

\begin{lemma}\label{lem:poly}
There is a polynomial $P\in\mathbb Q[Z]$ of degree less than $it$,
depending only on $p,i,t,l,h$, such that for every integer $z$,
\begin{equation}\label{eq:approx}
 P(z)\equiv F_i(z),\qquad P'(z)\equiv F_i'(z)\pmod{p^{it}}.
\end{equation}
\end{lemma}
\begin{proof}
For a $p$-integral rational $c$ put $f(Z)=c/(1+pcZ)$. Define
polynomials for $m,n\ge0$ by the finite recursion
\[
 \begin{aligned}
 P_{0,n}&=1,\qquad P_{m,0}=0\quad(m\ge1),\\
 P_{m,n}&=cP_{m-1,n}-pcZP_{m,n-1}\quad(m,n\ge1).
 \end{aligned}
\]
For $n\ge1$, induction on $m+n$ gives $\deg P_{m,n}<n$.
The first summand preserves this bound. The second vanishes at $n=1$,
and for $n>1$ multiplication by $Z$ increases the preceding degree
bound by only one.

Put $E_{m,n}=P_{m,n}-f^m$. For $m,n\ge1$ the relation
$(1+pcZ)f^m=cf^{m-1}$ gives
\[
 \begin{aligned}
 E_{m,n}&=cE_{m-1,n}-pcZ E_{m,n-1},\\
 E'_{m,n}&=cE'_{m-1,n}-pcE_{m,n-1}-pcZ E'_{m,n-1}.
 \end{aligned}
\]
When $m=0$ both errors vanish. When $n=0$ and $m>0$,
$f^m$ and $(f^m)'=-mpf^{m+1}$ are $p$-integral at integers.
In each recursion the terms at precision $n-1$ acquire a factor $p$,
and the remaining terms are already known to precision $n$. Joint
induction therefore gives, for every integer $z$,
\[
 v_p(E_{m,n}(z))\ge n,\qquad v_p(E'_{m,n}(z))\ge n .
\]
Take $m=i$, $n=it$ and add the polynomials obtained with $c=p^{t-1}/a$
for $l<a\le h$. Each such $c$ is $p$-integral, since $a<p^t$.
The sum still has degree less than $it$. The ultrametric inequality,
together with the error estimate for the omitted terms, gives
\eqref{eq:approx}.
\end{proof}

\subsection{Interpolation and the number of recovered digits}\label{sec:interp}
\begin{lemma}[Interpolation]\label{lem:interp}
Let $m$ be a nonnegative integer, let $P\in\mathbb Q[Z]$ have degree
at most $m$, and let $\alpha>\beta$ be integers. The integers $z$ satisfying
\[
 v_p(P(z))\ge\alpha,\qquad v_p(P'(z))\le\beta
\]
occupy at most $m$ residue classes modulo $p^{\alpha-\beta}$.
\end{lemma}
\begin{proof}
A constant polynomial has zero derivative and gives no such point.
Suppose $m\ge1$ and choose representatives $z_0,\ldots,z_m$ from
distinct such classes. Write $B_j=\prod_{a\ne j}(z_j-z_a)$ and choose
$j$ maximizing $v_p(B_j)$. The polynomial
\[
 Q(Z)=\frac{P(Z)-P(z_j)}{Z-z_j}
\]
has degree at most $m-1$ and satisfies $Q(z_j)=P'(z_j)$.
Lagrange interpolation at the $m+1$ points and comparison of the
coefficients of $Z^m$ give
\[
 Q(Z)=\sum_{a=0}^m\frac{Q(z_a)}{B_a}\prod_{b\ne a}(Z-z_b),
 \qquad \sum_{a=0}^m\frac{Q(z_a)}{B_a}=0.
\]
For $a\ne j$, the distinctness of the classes gives
$v_p(z_a-z_j)<\alpha-\beta$. Since $v_p(B_a)\le v_p(B_j)$, we obtain
\[
 v_p\!\left(\frac{Q(z_a)}{B_a}\right)
 \ge\alpha-v_p(z_a-z_j)-v_p(B_a)
 >\beta-v_p(B_j).
\]
The $j$th summand, however, has valuation at most
$\beta-v_p(B_j)$. A unique summand of strictly least valuation
cannot occur in a zero sum.
\end{proof}

\begin{proposition}[Residue classes of a common prefix]\label{prop:residues}
Fix $p,D,t,l,h$ as in Section~\ref{sec:poly}. For $1\le i<p$ define
\[
 k_i(t)=\min\{t,\max(0,it-\nu_{i+1}-1)\},
\]
with $k_i(t)=0$ when $\nu_{i+1}=+\infty$. For fixed $i,k$ consider
all pairs of admissible endpoints satisfying $\nu_i\ge it$ and
$k_i(t)=k$. Their common prefixes $X$, obtained by deleting the last
$D$ digits, occupy at most $pt$ classes modulo $p^k$. Both $X$ and the
unobserved digits may vary. The prefix need not be the longest common
prefix, and equal endpoints are allowed.
\end{proposition}
\begin{proof}
There is only one residue class for $k=0$. If $k>0$, then
$\nu_{i+1}+1\le it-k<it$. Since $p\nmid i$, we have
$v_p(F_i'(X))=\nu_{i+1}+1$. Lemma~\ref{lem:poly} gives the same
polynomial $P$ for all pairs under consideration. It satisfies
$v_p(P(X))\ge it$ and $v_p(P'(X))=\nu_{i+1}+1$, the latter by strict
inequality with the precision $it$. Apply Lemma~\ref{lem:interp} with
$\alpha=it$ and $\beta=it-k$. The number of classes is at most
$it-1\le pt$.
\end{proof}

Return to the case of distinct leading digits in Section~\ref{sec:mom}.
For $1\le t\le D$ let $q=q(t)$ be the first positive integer with
$\nu_q<qt$. Since $\nu_1\ge D$ and $\nu_{p-1}=0$, we have
$2\le q\le p-1$. Thus $i=q-1$ satisfies $\nu_i\ge it$ and is available
in Proposition~\ref{prop:residues}. We write
\begin{equation}\label{eq:gain}
 k(t)=k_{q-1}(t)=\min\{t,\max(0,(q-1)t-\nu_q-1)\}.
\end{equation}

\section{The loss over all scales for a fixed pair}\label{sec:loss}
\running{Loss over all scales}

\subsection{A weighted estimate}
Read two distinct admissible indices from left to right, starting at a
boundary after a common prefix. Suppose they agree for $r$ more digits
before the first difference. Fix $D,X,V,U$ and the entire sequence
$(\nu_i)$ at this first difference as in Section~\ref{sec:mom}.
If the window length is $sB$ digits for a positive integer $B$, the
visible length starting at the first difference is $t=sB-r$.
One consequence of our estimate will be
\begin{equation}\label{eq:blockloss}
 \sum_{\substack{s\ge p^2,\ sB\ge2r+1\\1\le t=sB-r\le D}}
 \frac{t-k(t)}{Bs^2}\le100(1+\log p).
\end{equation}
For the tree argument we need the small scales and the scales at
which the first difference has only just become visible. For integers
$s\ge2$ put
\[
 w_s=\frac1{s(s-1)}=\frac1{s-1}-\frac1s,\qquad
 sw_s\le\frac2s .
\]
If $T\subseteq\{m,m+1,\ldots\}$ is finite and $m\ge2$, summing over
the whole interval from $m$ to $\max T$ gives
$\sum_{s\in T}w_s\le1/(m-1)\le2/m$. This holds also for $T=\varnothing$.
We shall use $\sum_{j=1}^p1/j\le1+\log p$, obtained by bounding
$1/j$ by $\int_{j-1}^j dx/x$ for $j\ge2$.

\begin{lemma}[Loss over all scales]\label{lem:loss}
Fix a prime $p$, integers $B\ge1$, $r\ge0$ and a family
$\lambda_i\in\mathbb Z_{\ge0}\cup\{+\infty\}$ for $1\le i\le p$,
independent of $s$. Let $T$ be a finite set of integers $s\ge2$.
For each $s\in T$ let $\ell_s$ be a nonnegative integer. We allow
$\ell_s=0$. Otherwise require $t=sB-r>0$ and the existence of
$1\le i\le p$ such that
\begin{equation}\label{eq:witness}
 \lambda_i<(i+1)t,\qquad
 k=\min\{t,\max(0,it-\lambda_i-1)\},\qquad
 \ell_s=sB+r-k .
\end{equation}
The order $i$ may depend on $s$. Then
\begin{equation}\label{eq:loss}
 \sum_{s\in T}w_s\ell_s\le100B\log(2p).
\end{equation}
\end{lemma}
\begin{proof}
Discard terms with $\ell_s=0$. If none remain the claim follows.
Continue to denote the remaining set by $T$. With $m=\min T$ we
have $r<mB$, so the common contribution $2r$ satisfies
\[
 \sum_{s\in T}w_s\,2r\le\frac{4r}{m}\le4B .
\]
The remainder is $a_s=\ell_s-2r=t-k$, with
$0\le a_s\le t\le sB$. Since $sw_s\le2/s$,
\[
 \sum_{\substack{s\in T\\s\le p}} w_s a_s
 \le 2B\sum_{s=1}^p\frac1s\le 2B(1+\log p).
\]

\medskip
\noindent\textit{The span of the scales of a given order.}
For each $s>p$ with $a_s>0$, choose one order witnessing
\eqref{eq:witness} and group these scales by the chosen order.
Write $T_i$ for the group of order $i$. We claim
\begin{equation}\label{eq:span}
 \sum_{s\in T_i}w_s a_s \le B\left(\frac2p+\frac8i\right).
\end{equation}
For a nonempty group write $m=\min T_i$, $n=\max T_i$ and $t_j=jB-r$.
Every scale in the group uses the same finite value $\lambda_i$.

If $i=1$, then $k=\max(0,t-\lambda_1-1)$, whence $a_s\le\lambda_1+1$.
At the smallest scale, $\lambda_1<2t_m$. Integrality gives
$\lambda_1+1\le2t_m\le2mB$. The tail bound gives a contribution
at most $(2/m)\cdot2mB=4B$, which implies \eqref{eq:span}.

Suppose $i\ge2$. At the largest scale the assumption $a_n>0$
implies $k<t_n$, hence $it_n-\lambda_i-1<t_n$.
At the smallest scale both sides of $\lambda_i<(i+1)t_m$ are
integers. Combining the inequalities gives
\[
 (i-1)t_n<\lambda_i+1\le(i+1)t_m .
\]
Substitute $t_n=t_m+(n-m)B$ and cancel the common part to obtain
$(i-1)(n-m)B<2t_m\le2mB$. Since $i\le2(i-1)$,
\[
 (n-m)i\le4m,\qquad |T_i|\le n-m+1\le 1+\frac{4m}{i}.
\]
Each $w_s a_s$ is at most $2B/s\le2B/m$, and $m>p$. Thus
\[
 \sum_{s\in T_i}w_s a_s
 \le\frac{2B}{m}\left(1+\frac{4m}{i}\right)
 \le B\left(\frac2p+\frac8i\right).
\]
The $1$ in the cardinality bound accounts for a group consisting
of a single scale. This proves \eqref{eq:span}.

Summing \eqref{eq:span} over $1\le i\le p$ costs at most
$B(2+8(1+\log p))$. Adding the common contribution and the small
scales gives the bound
\[
 B\big(4+2(1+\log p)+2+8(1+\log p)\big)
 =B(16+10\log p)\le100B\log(2p),
\]
where we used $\log2\ge1/2$.
\end{proof}

\paragraph{Deduction of \eqref{eq:blockloss}.}
Set $\lambda_i=\nu_{i+1}$ for all $1\le i\le p$. On the finite range
of \eqref{eq:blockloss}, use $i=q(t)-1$ from \eqref{eq:gain} and
$\ell_s=sB+r-k(t)$. These choices satisfy \eqref{eq:witness}.
Because $0\le t-k(t)\le\ell_s$ and $s^{-2}\le w_s$, the sum in
\eqref{eq:blockloss} is at most
$B^{-1}\sum_s w_s\ell_s\le100\log(2p)\le100(1+\log p)$.
We shall apply the stronger estimate \eqref{eq:loss} directly with
$B=1$.

\section{Conditional sampling on a finite prefix tree}\label{sec:tree}
\running{Conditional sampling}

\subsection{Boundaries and words}
Fix a prime $p$, a prefix $b\ge0$ and a depth $d\ge1$. Let $S$ be
any nonempty set of admissible indices in $[p^db,p^d(b+1))$ and put
$N=|S|$. We view an index as a path from its most significant digit
to its least significant digit. We shall bound $\log N$ by measuring
the branching at different boundaries of the tree.

The boundary $v$ has $v$ digits still unread on its right. For
nonnegative integers $v,e,s$ put
\[
 A_v(x)=\left\lfloor\frac{x}{p^v}\right\rfloor,\qquad
 W_{e,s}(x)=A_e(x)\bmod p^s,\qquad 0\le W_{e,s}(x)<p^s .
\]
We take least nonnegative residues. Number the positions from zero
at the least significant digit. Then $W_{e,s}$ consists of positions
$e$ through $e+s-1$, read in the usual order.

At $v=e+s$ call the $s$ digits just to the left of the boundary the
\term{past word} $P$, and the $s$ digits just to its right the
\term{future word} $F$. In Figure~\ref{fig:words}, a second leaf $y$
with $A_v(y)=A_v(x)$ shares $P$. Its future word is $G$.

\begin{figure}[hbp]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(396,85)
  \put(23,37){\color{neutral}\rule{100pt}{22pt}}
  \put(23,13){\color{neutral}\rule{100pt}{22pt}}
  \put(125,37){\color{past}\rule{92pt}{22pt}}
  \put(125,13){\color{past}\rule{92pt}{22pt}}
  \put(219,37){\color{future}\rule{92pt}{22pt}}
  \put(219,13){\color{future}\rule{92pt}{22pt}}
  \put(313,37){\color{neutral}\rule{78pt}{22pt}}
  \put(313,13){\color{neutral}\rule{78pt}{22pt}}
  \put(217.5,10){\color{accent}\rule{1pt}{55pt}}
  \put(124,59){\color{slate}\rule{0.4pt}{5pt}}
  \put(312,59){\color{slate}\rule{0.4pt}{5pt}}
  \put(391,59){\color{slate}\rule{0.4pt}{5pt}}
  \small
  \put(0,37){\makebox(20,22){$x$}}
  \put(0,13){\makebox(20,22){$y$}}
  \put(23,37){\makebox(100,22){$A_{e+2s}(x)$}}
  \put(23,13){\makebox(100,22){$A_{e+2s}(x)$}}
  \put(125,37){\makebox(92,22){$P$}}
  \put(125,13){\makebox(92,22){$P$}}
  \put(219,37){\makebox(92,22){$F$}}
  \put(219,13){\makebox(92,22){$G$}}
  \put(313,37){\makebox(78,22){$x\bmod p^e$}}
  \put(313,13){\makebox(78,22){$y\bmod p^e$}}
  \put(99,66){\makebox(50,14){$e+2s$}}
  \put(183,66){\makebox(70,14){\color{accent}$v=e+s$}}
  \put(302,66){\makebox(20,14){$e$}}
  \put(386,66){\makebox(10,14){$0$}}
  \sffamily\footnotesize\color{slate}
  \put(23,0){\makebox(100,12){higher digits}}
  \put(125,0){\makebox(92,12){past}}
  \put(219,0){\makebox(92,12){future}}
  \put(313,0){\makebox(78,12){last $e$ digits}}
\end{picture}
\endgroup
\caption{Two leaves in the same node at $v$. The labels above the
rows count digits remaining to the right. The common prefix includes
the past word $P$.}\label{fig:words}
\end{figure}

Division with remainder gives, for every $t\ge0$,
\begin{equation}\label{eq:digits}
 \begin{aligned}
 A_e(x)&=p^s A_{e+s}(x)+W_{e,s}(x),\\
 W_{e,s+t}(x)&=W_{e,s}(x)+p^s W_{e+s,t}(x).
 \end{aligned}
\end{equation}
In particular, equality of the prefixes at $e$ is equivalent to equality
of the prefixes at $e+s$ together with equality of the intervening words.
The second identity gives $W_{e,2s}(x)=F+p^sP$.

Put $S_v(x)=\{y\in S:A_v(y)=A_v(x)\}$ and $c_v(x)=|S_v(x)|$.
For $x\in S$,
\begin{equation}\label{eq:node}
 1\le c_v(x)\le p^v,\qquad c_v(x)\le c_{v+1}(x),\qquad
 c_v(x)=N\quad(v\ge d).
\end{equation}
Indeed, reduction modulo $p^v$ is injective on each node. Removing
one more digit preserves prefix equality, and $A_d(x)=b$ throughout
$S$. A window extending left beyond the $d$ free digits reads the
common digits of $b$, padded by leading zeros as necessary. This lets
us sum over the same range $0\le e<d$ at every scale. All sums over
positions or words with only an upper bound in the subscript start
at zero.

\subsection{The two marginals and the conditional entropy}\label{sec:sample}
Fix $v$. Choose $x$ uniformly in $S$ and, conditionally on $x$,
choose $y$ uniformly in $S_v(x)$, allowing $y=x$. For any real
function $\varphi$ of the sampled pair, write
\[
 \Pi_v[\varphi]=\sum_{x\in S}\frac1{c_v(x)}
     \sum_{y\in S_v(x)}\varphi(x,y).
\]
This is $N$ times the expectation. If $y\in S_v(x)$ then $S_v(y)=S_v(x)$,
so the pair weights are symmetric. Summing first over the other variable
gives
\begin{equation}\label{eq:marg}
 \Pi_v[f(x)]=\Pi_v[f(y)]=\sum_{x\in S}f(x),\qquad \Pi_v[1]=N.
\end{equation}
Both marginals are uniform after division by $N$. Once $v$ is fixed,
the sampling law is independent of the length of the future word.

Let $1\le s\le v$, $e=v-s$, $F=W_{e,s}(x)$ and $G=W_{e,s}(y)$.
For $z\in S$ set
\[
 \theta_{e,s}(z)=\frac{c_e(z)}{c_{e+s}(z)},\qquad
 R_{e,s}=\sum_{z\in S}\log\frac{c_{e+s}(z)}{c_e(z)} .
\]
Inside $S_v(x)$ the leaves with the same future word as $y$ form
exactly $S_e(y)$, by \eqref{eq:digits}. Thus the conditional probability
of the observed value of $G$ given $x$ is $\theta_{e,s}(y)$. In
particular $\Pr(G=F\mid x)=\theta_{e,s}(x)$. It follows from
\eqref{eq:marg} and conditional averaging that
\begin{equation}\label{eq:conditional}
 \begin{aligned}
 N\mathsf H(G\mid x)&=\Pi_v[-\log\theta_{e,s}(y)]=R_{e,s},\\
 \Pi_v[\mathbf1_{\{F=G\}}f(x)]&=\sum_{x\in S}\theta_{e,s}(x)f(x).
 \end{aligned}
\end{equation}
Here $\mathsf H(G\mid x)$ denotes the Shannon conditional entropy in
natural units, the expectation of minus the logarithm of the observed
conditional probability. We shall use the second identity with
a function $f$ that can have either sign.

\subsection{Recovering the leaf count}
For any sequence $(a_e)_{e\ge0}$, splitting the sum of its first
$d+s$ terms at $s$ and at $d$ gives
\begin{equation}\label{eq:slide}
 \sum_{e=0}^{d-1}(a_{e+s}-a_e)=\sum_{j=0}^{s-1}(a_{d+j}-a_j).
\end{equation}
For each $x$ apply this identity with $a_e=\log c_e(x)$.
By \eqref{eq:node}, the positive end contributes $s\log N$ and the
subtracted sum is at most $\sum_{j<s}j\log p\le s^2\log p$.
Summing over $x$ gives
\begin{equation}\label{eq:lower}
 \sum_{e<d}R_{e,s}\ge sN\log N-Ns^2\log p.
\end{equation}

\subsection{Truncated information}\label{sec:info}
For a word $0\le a<p^s$ define its empirical frequency and its
auxiliary weight by
\[
 f_{e,s}(a)=\frac{\#\{x\in S:W_{e,s}(x)=a\}}N,\qquad
 m_{e,s}(a)=\max\{f_{e,s}(a),p^{-s}\}.
\]
Write
\[
 I_{e,s}(x)=-\log m_{e,s}(W_{e,s}(x)),\qquad
 H_{e,s}=\sum_{x\in S}I_{e,s}(x).
\]
The two subscripts distinguish this sum of information values from
the harmonic number $H_n$. The truncation lets us bound each leaf's
contribution when dealing with a signed difference in
Section~\ref{sec:drift}. A rare word can have self-information much
larger than the average entropy.

\begin{lemma}\label{lem:clip}
For all $e,s\ge0$ and every $x\in S$,
\begin{equation}\label{eq:clip}
 \sum_{a<p^s}m_{e,s}(a)\le2,\quad
 0\le I_{e,s}(x)\le s\log p,\quad I_{e,s}(x)\le I_{e,s+1}(x).
\end{equation}
\end{lemma}
\begin{proof}
Sum $\max(f,p^{-s})\le f+p^{-s}$ over the $p^s$ possible words to
get the first inequality. The bounds on $I_{e,s}$ follow from
$p^{-s}\le m_{e,s}(a)\le1$. For fixed $e$, reducing the longer word
modulo $p^s$ gives the shorter one. Thus the set of leaves matching
the longer word of $x$ is contained in the set matching its shorter
word. The frequency of the observed word and the floor $p^{-s}$ both
decrease weakly as $s$ grows. Their maximum does too, proving the
last assertion.
\end{proof}

\paragraph{Comparison with entropy.}
The weights need not sum to one. For example, take $p=3$,
$S=\{0,2,7,22\}$ in the block $[0,27)$, $e=0$ and $s=1$.
The frequencies in residue order are $1/4,1/2,1/4$. The auxiliary
weights $1/3,1/2,1/3$ sum to $7/6$.

For a uniform leaf $x$ let $W=W_{e,s}(x)$ and abbreviate
$f=f_{e,s}$ and $m=m_{e,s}$. With
$\mathsf H(W)=-\sum_{a:f(a)>0}f(a)\log f(a)$, grouping by words gives
\[
 \begin{aligned}
 0\le N\mathsf H(W)-H_{e,s}
 &=N\sum_{a:f(a)>0} f(a)\log\frac{m(a)}{f(a)}\\
 &\le N\sum_{a:f(a)>0}\big(m(a)-f(a)\big)\le N .
 \end{aligned}
\]
The lower bound uses $m\ge f$. The upper bounds use
$\log u\le u-1$, then \eqref{eq:clip} and $\sum_a f(a)=1$.
Below we sum the weights directly, retaining their mass factors.
We will also use the consequences
\[
 0\le H_{e,s}\le Ns\log p,\qquad H_{e,s}\le H_{e,s+1}.
\]
These inequalities remain valid beyond depth $d$, which will be
important when we pair neighboring scales.

\section{Restricting the past word by two future words}\label{sec:recovery}
\running{Two future words}

\subsection{Locating the first difference}
Fix $s\ge1$, $e\ge0$ and $v=e+s$. Sample $x,y$ as in
Section~\ref{sec:sample} and put $J=W_{e,2s}(x)$. Because
$A_v(x)=A_v(y)$, the notation of Section~\ref{sec:tree} gives
\[
 P=W_{v,s}(x),\quad F=W_{e,s}(x),\quad G=W_{e,s}(y),\quad J=F+p^sP .
\]
We will assign nonnegative weights to triples $(P,F,G)$.
When $F=G$ it suffices to describe $P$ and $F$.
First assume $F\ne G$.

Let $D=\min\{j\ge0:A_j(x)=A_j(y)\}$. The set contains $v$.
If $D\le e$ then $A_e(x)=A_e(y)$, contradicting $F\ne G$. Hence
\[
 e<D\le v,\qquad r=v-D<s,\qquad t=s-r=D-e .
\]
Set $X=A_D(x)=A_D(y)$ and write $V,U$ for the residues of $x,y$
modulo $p^D$ in increasing order. Equal leading digits of the two
suffixes would give $A_{D-1}(x)=A_{D-1}(y)$, contrary to the
minimality of $D$. We can therefore use the first and last moment
estimates of Section~\ref{sec:mom}.

Since $D=e+t$ and $t\le s$, division with remainder gives
\[
 \left\lfloor\frac{x\bmod p^D}{p^e}\right\rfloor
 =A_e(x)\bmod p^t=F\bmod p^t .
\]
The same holds for $y$. Taking floors preserves order, so $l,h$ in
Section~\ref{sec:poly} are the smaller and the larger of $F\bmod p^t$
and $G\bmod p^t$. This ordering is used only to form the moments.
In the joint word $J$, the future word $F$ still belongs to the first path.

\subsection{Candidate residues for a given label}
Fix two words $0\le f,g<p^s$ and a label $(r,i,k)$ with
$0\le r<s$, $1\le i<p$ and $0\le k\le s$. Set $D=v-r$,
$t=s-r$, and obtain $l,h$ by reducing $f,g$ modulo $p^t$ and
ordering the results as above. Let $\mathcal Z_{rik}(f,g)$ consist of
the integers $z\in[0,p^k)$ for which there exist $X\ge0$ and
$0\le V\le U<p^D$ with both endpoints $p^DX+V,p^DX+U$ admissible and
\[
 \begin{gathered}
 X\bmod p^k=z,\quad
 \lfloor V/p^{D-t}\rfloor=l,\quad\lfloor U/p^{D-t}\rfloor=h,\\
 \nu_i\ge it,\qquad k_i(t)=k .
 \end{gathered}
\]
The valuations in these conditions are those of the witnessing
endpoints. Proposition~\ref{prop:residues} gives
\[
 |\mathcal Z_{rik}(f,g)|\le pt\le ps .
\]
Thus we may include all unobserved tails compatible with the data,
even equal suffixes. For $k>t$ the set is empty by the definition of
$k_i(t)$.

\subsection{Weights for past words}\label{sec:catalogue}
Complete a residue $z$ by adjoining higher digits represented by an
integer $u$, then delete the last $r$ digits. The candidate set is
\[
 \mathcal A_{rik}(f,g)=
 \left\{\left\lfloor\frac{z+p^k u}{p^r}\right\rfloor:
 z\in\mathcal Z_{rik}(f,g),\ 0\le u<p^{s+r-k}\right\}.
\]
Since $0\le z+p^ku<p^{s+r}$, every candidate belongs to $[0,p^s)$.
There are at most $ps\,p^{s+r-k}$ candidates. If $z=X\bmod p^k$ for
the actual common prefix belongs to the specified residue set, take
\[
 u=\lfloor X/p^k\rfloor\bmod p^{s+r-k}.
\]
Then $z+p^k u=X\bmod p^{s+r}$. Since $A_v(x)=\lfloor X/p^r\rfloor$,
\[
 \left\lfloor\frac{z+p^k u}{p^r}\right\rfloor
 =\left\lfloor\frac X{p^r}\right\rfloor\bmod p^s=P.
\]
This also works for $k=0$ and for $k\le r$. The auxiliary integer
$u$ has served its purpose. We now let $a\in[0,p^s)$ denote the value
of a past word, and assign it weight
\[
 \mathcal B_{v,s}(f,g,a)=
 \sum_{r=0}^{s-1}\sum_{i=1}^{p-1}\sum_{k=0}^s
 \frac{\mathbf1_{\{a\in\mathcal A_{rik}(f,g)\}}}
 {2p^2s^3\,p^{s+r-k}} .
\]
On summing over $a$, each label contributes at most $ps/(2p^2s^3)$.
There are at most $sp(s+1)$ labels. Counting all overlaps with
multiplicity, we obtain
\begin{equation}\label{eq:budget}
 \sum_{a<p^s}\mathcal B_{v,s}(f,g,a)
 \le sp(s+1)\frac{ps}{2p^2s^3}=\frac{s+1}{2s}\le1 .
\end{equation}

\paragraph{Cost of an observed pair.}
When $F\ne G$, take $D,r,t,X$ from the actual pair. Choose $i,k$
satisfying all of
\[
 1\le i<p,\quad \nu_{i+1}<(i+1)t,\quad k=k_i(t),\quad
 X\bmod p^k\in\mathcal Z_{rik}(F,G).
\]
Such a choice exists. Indeed, use $i=q(t)-1$ and $k=k(t)$ from
\eqref{eq:gain}. The actual $X,V,U$ witness membership of the residue.
For each ordered pair and window fix one eligible choice. Define
$\ell_{v,s}(x,y)=s+r-k$. Since $P$ is in the corresponding candidate
set, that summand alone gives
\begin{equation}\label{eq:sample}
 \mathcal B_{v,s}(F,G,P)\ge\frac1{2p^2s^3\,p^{\ell_{v,s}(x,y)}}.
\end{equation}
When $F=G$ set $\ell_{v,s}=0$. When $F\ne G$, we have
$0\le k\le s-r$, so $\ell_{v,s}=s+r-k\ge 2r$.
Thus in the latter case the cost vanishes if and only if $r=0$
and $k=s$. We distinguish the two cases by word equality, without
inferring equality from the cost.

\subsection{Total weight and two groupings}
Abbreviate $m=m_{e,s}$, $m_-=m_{e+s,s}$,
$m_2=m_{e,2s}$ and $\mathcal B=\mathcal B_{v,s}$.
For $0\le a,f,g<p^s$ put
\[
 C(a,f,g)=\mathbf1_{\{f=g\}}m_-(a)m(f)+m(f)m(g)\mathcal B(f,g,a).
\]
The first term describes coincident future words. The second uses
the recovery construction of Section~\ref{sec:catalogue}.
By \eqref{eq:clip} and \eqref{eq:budget},
\begin{equation}\label{eq:code}
 \begin{aligned}
 \sum_{a,f,g}C(a,f,g)
 &=\left(\sum_a m_-(a)\right)\left(\sum_f m(f)\right)
   +\sum_{f,g}m(f)m(g)\sum_a \mathcal B(f,g,a)\\
 &\le 2\cdot2+2\cdot2=8 .
 \end{aligned}
\end{equation}
To use this sum on the sample space we must count different
realizations of the same triple. Define
\[
 Z(x,y)=\frac{C(P,F,G)}{m_2(J)\,\theta_{e,s}(y)} .
\]
The denominator is positive. In the numerator, the first term in $C$
ensures positivity if $F=G$, and \eqref{eq:sample} ensures it otherwise.

\begin{lemma}\label{lem:ratio}
Under the sampling rule at $v=e+s$, we have $\Pi_v[Z]\le8N$.
\end{lemma}
\begin{proof}
First fix $x$. Since $c_v(y)=c_v(x)$ throughout $S_v(x)$,
\[
 \frac1{c_v(x)}\sum_{y\in S_v(x)} Z(x,y)
 =\frac1{m_2(J)}\sum_{y\in S_v(x)}\frac{C(P,F,G)}{c_e(y)} .
\]
Group the inner sum by $G=g$. Each nonempty group is a set
$S_e(y)$, and $c_e(y)$ is its size for every member of the group.
It therefore contributes $C(P,F,g)$ exactly once. Adding the missing
values of $g$ can only increase the bound. With
$\overline C(a,f)=\sum_g C(a,f,g)$ the conditional average is at most
$\overline C(P,F)/m_2(J)$.

Now group the leaves $x$ by $(P,F)=(a,f)$. Every leaf in this group
has $J=f+p^sa$, so the size of the group is at most
$N f_{e,2s}(f+p^sa)\le N m_2(f+p^sa)$. It follows that
\[
 \Pi_v[Z]\le\sum_{x\in S}\frac{\overline C(P,F)}{m_2(J)}
 \le N\sum_{a,f}\overline C(a,f)\le8N .
\]
The first grouping took place inside a conditional node and the second
in the full leaf set. Neither grouping needs independence of $F$ and $G$.
\end{proof}

\subsection{A logarithmic inequality for each sample}
Write $I_F=I_{e,s}(x)$, $I_G=I_{e,s}(y)$,
$I_P=I_{e+s,s}(x)$, $I_J=I_{e,2s}(x)$ and $\ell=\ell_{v,s}(x,y)$.
The definition of $Z$ and $\log Z\le Z-1$ give
\begin{equation}\label{eq:logstep}
 I_J-\log\theta_{e,s}(y)=-\log C(P,F,G)+\log Z
 \le-\log C(P,F,G)+Z-1 .
\end{equation}

\paragraph{Different future words.}
If $F\ne G$, the second term in $C$ and \eqref{eq:sample} imply
\[
 -\log C(P,F,G)
 \le I_F+I_G+\ell\log p+\log2+2\log p+3\log s .
\]
The last three terms give $\log(2p^2s^3)$. Since $\log2\le1$,
the $-1$ in \eqref{eq:logstep} absorbs $\log2$.

\paragraph{Coincident future words.}
If $F=G$, then $I_G=I_F$. The first term in $C$ gives
\[
 -\log C(P,F,G)\le I_P+I_F
 =I_F+I_G+(I_P-I_F).
\]
The difference $I_P-I_F$ can have either sign. Combining the cases
and using $\log p,\log s,\ell\ge0$, we find
\[
 \begin{aligned}
 I_J-\log\theta_{e,s}(y)
 \le{}& I_F+I_G+\mathbf1_{\{F=G\}}(I_P-I_F)\\
 &+\ell\log p+2\log p+3\log s+Z .
 \end{aligned}
\]
Define the collision correction $D_{e,s}$, the total path cost
$L_{v,s}$ and the overhead $K_s$ by
\[
 \begin{aligned}
 D_{e,s}&=\sum_{x\in S}\theta_{e,s}(x)\big(I_{e+s,s}(x)-I_{e,s}(x)\big),\\
 L_{v,s}&=\Pi_v[\ell_{v,s}],\qquad
 K_s=8+2\log p+3\log s .
 \end{aligned}
\]
Thus the mean cost of a sampled pair is $L_{v,s}/N$.
Apply $\Pi_v$ to the sample inequality. By \eqref{eq:marg},
$\Pi_v[I_F+I_G]=2H_{e,s}$ and $\Pi_v[I_J]=H_{e,2s}$.
The two identities in \eqref{eq:conditional} give $R_{e,s}$ on the
left and $D_{e,s}$ for the indicator term on the right.
Lemma~\ref{lem:ratio} contributes $8N$. Rearrangement yields
\begin{equation}\label{eq:compare}
 R_{e,s}\le 2H_{e,s}-H_{e,2s}+D_{e,s}
       +(\log p)L_{e+s,s}+NK_s .
\end{equation}
This comparison holds for every $e\ge0$ and $s\ge1$, including at
nodes with just one possible future word.

\section{The collision correction and the cost of a pair}\label{sec:drift}
\running{Collisions and path costs}

\subsection{The sign in the absence of branching}
By \eqref{eq:conditional}, the contribution of each leaf to $R_{e,s}$
is $-\log\theta_{e,s}(x)\ge0$. A node contributes zero precisely when
all leaves in it have the same future word. Consequently $R_{e,s}=0$
if and only if this holds at \emph{every} occupied node. Even then
$2H_{e,s}-H_{e,2s}$ can be negative.

\paragraph{Example.}
Take $p=7$, $b=6$, $d=3$ and $S=\{2096,2390\}$.
Both leaves lie in $[2058,2401)$. To check admissibility, write
$j=7^a m$ with $7\nmid m$ in the sum for $7^3H_n$ and group by $a$.
Since $n<7^4$, all summands are $7$-integral. The four least
nonnegative residues modulo $7^4=2401$, with $m^{-1}$ denoting a
modular inverse, are
\[
 \begin{array}{c|rrrr}
 \displaystyle\sum_{\substack{1\le m\le n/7^a\\7\nmid m}}7^{3-a}m^{-1}
   &a=0&a=1&a=2&a=3\\ \hline
 n=2096&1029&392&2058&1323\\
 n=2390&1029&49&0&1323
 \end{array}
\]
The row sums are $2\cdot2401$ and $2401$. Thus $v_7(H_n)\ge1$ at
both indices.

Now take $e=0$ and $s=2$. Since
\[
 2096=42\cdot49+38,\qquad 2390=48\cdot49+38,
\]
both future words are $38$, whereas the past words are $42$ and $48$.
At $v=2$ each occupied node consists of one leaf, so $\theta_{0,2}=1$
on both leaves. The future word has information zero. The past word
and the joint word each have information $\log2$. Thus
\[
 R_{0,2}=0,\qquad
 2H_{0,2}-H_{0,4}=-2\log2,\qquad D_{0,2}=2\log2 .
\]
In this example $D_{0,2}$ exactly offsets the negative difference.
In general we need only an upper bound on the sum of the corrections.

\subsection{Shifting the boundary}
Fix $x\in S$ and $s\ge1$, and suppress $x$ in the notation.
The ratios of node sizes satisfy
\[
 \theta_{e,2s}=\frac{c_e}{c_{e+2s}}
 =\frac{c_e}{c_{e+s}}\frac{c_{e+s}}{c_{e+2s}}
 =\theta_{e,s}\theta_{e+s,s}
 \le\min\{\theta_{e,s},\theta_{e+s,s}\}.
\]
Put $a_e=\theta_{e,s}I_{e,s}$. Then $0\le a_e\le s\log p$.
Adding and subtracting $a_{e+s}$ gives
\begin{equation}\label{eq:shift}
 \begin{aligned}
 \theta_{e,s}(I_{e+s,s}-I_{e,s})
 &=(a_{e+s}-a_e)+(\theta_{e,s}-\theta_{e+s,s})I_{e+s,s}\\
 &\le(a_{e+s}-a_e)+(\theta_{e,s}-\theta_{e,2s})I_{e+s,s}\\
 &\le(a_{e+s}-a_e)+s\log p\,(\theta_{e,s}-\theta_{e,2s}).
 \end{aligned}
\end{equation}
The first inequality uses $I_{e+s,s}\ge0$ and
$\theta_{e,2s}\le\theta_{e+s,s}$. The new coefficient is nonnegative
because $\theta_{e,2s}\le\theta_{e,s}$. This permits the second
inequality, where we replace the information by $s\log p$.
The original coefficient can have either sign, so that substitution
would have been unjustified at the first step.

\subsection{The inequality at one scale}
For the same fixed $x$, apply \eqref{eq:slide} to the shifted difference
in \eqref{eq:shift}. This leaves $s$ terms at each end, giving
\[
 \sum_{e<d}(a_{e+s}-a_e)
   =\sum_{j<s}a_{d+j}-\sum_{j<s}a_j
   \le\sum_{j<s}s\log p=s^2\log p .
\]
Summing over $x\in S$, put
\[
 G_s=\sum_{e<d}\sum_{x\in S}
 \big(\theta_{e,s}(x)-\theta_{e,2s}(x)\big)\ge0 .
\]
It follows that
\begin{equation}\label{eq:drift}
 \sum_{e<d}D_{e,s}\le s\log p\,G_s+Ns^2\log p .
\end{equation}
Now set
\[
 E_s=\sum_{e<d}H_{e,s},\qquad
 \Lambda_s=\sum_{e<d}L_{e+s,s}.
\]
The second sum collects the costs over all boundaries used at this
scale. Sum \eqref{eq:compare} over $0\le e<d$ and use
\eqref{eq:lower} and \eqref{eq:drift} to obtain
\[
 \begin{aligned}
 sN\log N-Ns^2\log p
 &\le \sum_{e<d}R_{e,s}\\
 &\le 2E_s-E_{2s}+\sum_{e<d}D_{e,s}
        +(\log p)\Lambda_s+dNK_s\\
 &\le 2E_s-E_{2s}+s(\log p)G_s+Ns^2\log p\\
 &\hspace{2em}+(\log p)\Lambda_s+dNK_s .
 \end{aligned}
\]
Moving the negative term on the left to the right gives
\begin{equation}\label{eq:single}
 \boxed{\begin{aligned}
 sN\log N\le{}&2E_s-E_{2s}\\
 &+(\log p)\big(sG_s+\Lambda_s+2Ns^2\big)+dNK_s .
 \end{aligned}}
\end{equation}
The two occurrences of $Ns^2\log p$ come from the conditional entropy
lower bound and the collision upper bound, respectively. In $E_s$
we keep the lower end $e$ of each window fixed when changing its
length. Thus $E_s$ is nondecreasing. To estimate the path cost we
must instead keep the sampling boundary $v$ fixed.

\subsection{Summing over lengths at a fixed boundary}\label{sec:fixed}
For fixed $v\ge0$ let $T_v=\{s:2\le s\le d,\ s\le v\}$.
For each ordered pair of full leaves $x,y$ in the support of $\Pi_v$,
we claim that
\begin{equation}\label{eq:fixedpair}
 \sum_{s\in T_v}w_s\ell_{v,s}(x,y)\le100\log(2p).
\end{equation}
When $x=y$, every future word agrees and every cost is zero.
Otherwise fix
\[
 D=\min\{j:A_j(x)=A_j(y)\},\quad r=v-D,\quad X=A_D(x).
\]
The two remainders modulo $p^D$ give $V,U$ in increasing order.
We have $D\ge1$ since $x\ne y$, and $D\le v$ since $y\in S_v(x)$.
By minimality the leading suffix digits differ. Set
$\lambda_i=\nu_{i+1}$ using the moments of Section~\ref{sec:mom}.
This entire family is fixed before we choose a scale.

Take $s\in T_v$ and write $e=v-s$. If $s\le r$, then $e\ge D$,
so the two future words agree and the cost vanishes. If $s>r$,
then $e<D$. Agreement would imply $A_e(x)=A_e(y)$ by
\eqref{eq:digits}, a contradiction. Thus the first difference is visible
and $t=s-r=D-e$. The label chosen in Section~\ref{sec:catalogue} gives
\[
 \lambda_i<(i+1)t,\qquad \ell_{v,s}(x,y)=s+r-k_i(t).
\]
These are the hypotheses of Lemma~\ref{lem:loss} with $B=1$.
The order $i$ can vary with $s$, but every use of a particular $i$
refers to the same valuation of the fixed pair. This proves
\eqref{eq:fixedpair}.

Neither the support nor the weights of $\Pi_v$ involve $s$.
Interchanging the finite sums and using $\Pi_v[1]=N$ gives
\begin{equation}\label{eq:fixedv}
 \sum_{s\in T_v}w_s L_{v,s}
 =\Pi_v\!\left[\sum_{s\in T_v}w_s\ell_{v,s}\right]
 \le 100N\log(2p).
\end{equation}
For each $2\le s\le d$, the map $e\mapsto v=e+s$ embeds $0\le e<d$
into $s\le v<2d$. Since all $L_{v,s}$ are nonnegative,
\begin{equation}\label{eq:fees}
 \begin{aligned}
 \sum_{s=2}^d w_s \Lambda_s
 &\le\sum_{s=2}^d\sum_{s\le v<2d} w_s L_{v,s}\\
 &=\sum_{v=0}^{2d-1}\sum_{s\in T_v}w_s L_{v,s}
 \le 200dN\log(2p).
 \end{aligned}
\end{equation}
Only the sum of nonnegative costs has been enlarged. The signed
information differences still use the original range of $e$.

\section{Cancellation over integer scales and proofs of the bounds}\label{sec:sum}
\running{Summation over scales}

We multiply \eqref{eq:single} by $w_s$ and sum over $2\le s\le d$.
These sums are empty when $d=1$. As the window grows, the information
is nondecreasing and the collision probability is nonincreasing.
This explains the different choices of neighboring indices below.

\subsection{The information difference}
First observe that
\[
 2w_{2s-1}+2w_{2s}
 =2\left(\frac1{2s-2}-\frac1{2s}\right)
 =\frac1{s-1}-\frac1s=w_s .
\]
Put $U_s=2w_sE_s$ for $s\ge2$. Since $0\le E_{2s-1}\le E_{2s}$ by
\eqref{eq:clip},
\[
 U_{2s-1}+U_{2s}
 \le (2w_{2s-1}+2w_{2s})E_{2s}=w_sE_{2s}.
\]
Hence $w_s(2E_s-E_{2s})\le U_s-U_{2s-1}-U_{2s}$. The indices of the subtracted
terms run through $3,\ldots,2d$ exactly once. Summing gives
\begin{equation}\label{eq:whole}
 \sum_{s=2}^d w_s(2E_s-E_{2s})
 \le U_2-\sum_{j=d+1}^{2d}U_j
 \le E_2\le2dN\log p .
\end{equation}
Here $2w_2=1$ and each $H_{e,2}\le2N\log p$. The terms $U_j$ are
defined and nonnegative even for $j>d$, so dropping the negative
tail gives an upper bound.

\subsection{The collision probability difference}
Fix $e,x$ and write $\eta_s=\theta_{e,s}(x)$. The numerator $c_e(x)$
is fixed and the denominator $c_{e+s}(x)$ is nondecreasing. Thus
$1\ge\eta_s\ge\eta_{s+1}\ge0$. Set $V_s=\eta_s/(s-1)$ for $s\ge2$.
This time we pair $2s$ with $2s+1$, since
\[
 V_{2s}+V_{2s+1}\le
 \left(\frac1{2s-1}+\frac1{2s}\right)\eta_{2s}\le\frac{\eta_{2s}}{s-1}.
\]
Using $sw_s=1/(s-1)$ gives
$sw_s(\eta_s-\eta_{2s})\le V_s-V_{2s}-V_{2s+1}$.
The indices of the subtracted terms run through $4,\ldots,2d+1$. Consequently
\[
 \sum_{s=2}^d sw_s(\eta_s-\eta_{2s})
 \le V_2+V_3-\sum_{j=d+1}^{2d+1}V_j
 \le1+\frac12\le2 .
\]
For $d=1$ the tail in each estimate cancels the initial terms. Summing the collision estimate over $e<d$ and $x\in S$
gives
\begin{equation}\label{eq:gap}
 \sum_{s=2}^d w_s sG_s\le 2dN .
\end{equation}

\subsection{The left side, the endpoints and the overhead}

\paragraph{Weight on the left.}
For $s\ge2$,
$\log s-\log(s-1)=\log(1+1/(s-1))\le1/(s-1)$. Summation gives
\[
 \sum_{s=2}^d sw_s\ge\log d .
\]
Multiplication by $N\log N$ preserves the inequality since $N\ge1$.
At $d=1$ both sides of the display are zero.

\paragraph{The two endpoint terms.}
Since $s^2w_s=s/(s-1)\le2$, we have
\[
 \sum_{s=2}^d w_s\,(2Ns^2)\le4dN .
\]
This contribution carries a further factor $\log p$ in
\eqref{eq:single}.

\paragraph{Overhead.}
The difference formula for the weights gives $\sum_{s=2}^d w_s\le1$.
To sum the logarithmic part, set $\phi(z)=(\log z+2)/z$ for $z\ge1$.
Putting the terms over a common denominator gives
\[
 \phi(s-1)-\phi(s)-w_s\log s
 =\frac{2-s\log(s/(s-1))}{s(s-1)}\ge0 .
\]
Indeed, $\log(s/(s-1))\le1/(s-1)\le2/s$. It follows that
\[
 \sum_{s=2}^d w_s\log s\le\phi(1)-\phi(d)\le2 .
\]
Recalling $K_s=8+2\log p+3\log s$, we obtain
\begin{equation}\label{eq:overhead}
 \sum_{s=2}^d w_sK_s\le14+2\log p\le100\log(2p).
\end{equation}
For the final inequality, $\log2\ge1/2$ follows from
$\log(1/2)\le1/2-1$. Thus $\log(2p)\ge1$ and $\log p\le\log(2p)$.

\subsection{Combining the estimates}
Let $\alpha=\log p$ and $\beta=\log(2p)$. Insert \eqref{eq:whole},
\eqref{eq:gap}, \eqref{eq:fees} and the preceding three estimates
into the weighted sum of \eqref{eq:single}. We obtain
\begin{equation}\label{eq:total}
 \begin{aligned}
 N\log N\log d
 &\le 2dN\alpha+\alpha\big(2dN+200dN\beta+4dN\big)
     +100dN\beta\\
 &=dN\big(8\alpha+200\alpha\beta+100\beta\big).
 \end{aligned}
\end{equation}
The three terms in parentheses multiplied by $\alpha$ on the first
line come from collisions, path costs and the two shifts at the
endpoints, respectively.

\begin{proof}[Proof of Theorem~\ref{thm:prefix}]
Since $\alpha\ge1/2$ and $\beta\ge1$, we have
$8\alpha\le8\alpha\beta$ and $100\beta\le200\alpha\beta$.
Divide \eqref{eq:total} by $N>0$ to get
\[
 \log N\log d\le (8+200+200)d\alpha\beta=408d\alpha\beta .
\]
Also $N\le p^d$, so $\log N\le d\alpha$. Hence
\[
 \begin{aligned}
 \log N\log(2d)&=\log N\log d+\log N\log2\\
 &\le408d\alpha\beta+d\alpha\log2\le409d\alpha\beta .
 \end{aligned}
\]
This includes $d=1$. Dividing by $\log(2d)>0$ and $\alpha>0$,
and using $\log_p N\le d$ as well, gives
\[
 \log_p N\le d\min\!\left\{1,\frac{409\beta}{\log(2d)}\right\}
 \le409d\min\!\left\{1,\frac{\beta}{\log(2d)}\right\}.
\]
In every block containing an admissible index take $S$ to be the set
of all admissible indices in the block. An empty block satisfies the
count bound automatically. The maximum $M_p(d)$ is attained in a
nonempty block, proving \eqref{eq:prefix}.
\end{proof}

\subsection{Covering a translated interval}\label{sec:cover}
Given $A\ge0$ and $L\ge1$, put $a=\lfloor\log_p L\rfloor$ and
$t=p^a$. Then $t\le L<pt$. Write $A=bt+r$ with $0\le r<t$.
For $A\le n<A+L$,
\[
 bt\le n<bt+r+L<(b+p+1)t .
\]
The $p+1$ aligned blocks with prefixes $b,b+1,\ldots,b+p$, each
of length $t$, cover the interval. Taking the supremum gives
\[
 \sup_{A\ge0}\#\{A\le n<A+L:p\mid u_n\}\le(p+1)M_p(a).
\]
For $1\le L<p$ we have $a=0$ and $M_p(0)=1$. To use a single
constant for every length, note that $\log(16L)>1$ and
\[
 0<\log\log(16L)\le\log(16L)
 =4\log2+\log L\le4\log(2L).
\]
Therefore $\rho(L)\ge1/4$, so $c\le\exp(4\log c\cdot\rho(L))$
for every $c\ge1$.

\subsection{From depth to interval length}\label{sec:rate}
\begin{proof}[Proof of Theorem~\ref{thm:interval}]
Suppose first that $a\ge1$. The inequalities $p^a\le L<p^{a+1}$ give
\[
 \begin{aligned}
 a\log p&\le\log(2L),\\
 \log(16L)&<4\log2+(a+1)\log p\le(4+\log p)\,2a .
 \end{aligned}
\]
Set $\gamma_p=1+(4+\log p)/\log2$. Taking logarithms in the second
line and using $\log(2a)\ge\log2$, we find
\[
 \begin{aligned}
 \log\log(16L)
 &\le\log(2a)+\log(4+\log p)\\
 &\le\log(2a)+(4+\log p)\le\gamma_p\log(2a).
 \end{aligned}
\]
All denominators below are positive. The last two displays imply
\[
 \frac{a\log p}{\log(2a)}
 \le\frac{\gamma_p\log(2L)}{\log\log(16L)}=\gamma_p\rho(L).
\]
Apply \eqref{eq:prefix} at depth $a$, multiply by $\log p$ and bound
the minimum by its second argument to obtain
\[
 \log M_p(a)\le409\log(2p)\,\frac{a\log p}{\log(2a)}
 \le409\log(2p)\gamma_p\rho(L).
\]
For $a=0$ the left side is zero, so the last bound still holds.
The covering estimate of Section~\ref{sec:cover} now proves
\eqref{eq:interval} with
\[
 C_p=4\log(p+1)+409\log(2p)\gamma_p
\]
independently of $A$ and $L$.
\end{proof}

\subsection{Exceptions for a fixed denominator divisor}\label{sec:den}
We prove the first assertion of Corollary~\ref{cor:den}.
Start with $t=p^j$, $j\ge1$. If $t\nmid d_n$, the quotient
$\lfloor n/t\rfloor$ is admissible for $p$ by \eqref{eq:dencrit}.
For $A\le n<A+L$ we have
\[
 \left\lfloor\frac A t\right\rfloor
 \le\left\lfloor\frac n t\right\rfloor
 \le\left\lfloor\frac{A+(L-1)t}{t}\right\rfloor
 =\left\lfloor\frac A t\right\rfloor+L-1 .
\]
Indeed $n\le A+L-1\le A+(L-1)t$. Each quotient has at most $t$
preimages, since the quotient and the remainder determine $n$.
Apply \eqref{eq:interval} to the interval of length $L$ containing
these quotients. By $\rho(L)\ge1/4$,
\[
 \#\{A\le n<A+L:t\nmid d_n\}
 \le t\exp(C_p\rho(L))\le\exp\big((4\log t+C_p)\rho(L)\big).
\]

For $q>1$ write $q=\prod_{p\mid q}p^{j_p}$ with the product over
the distinct prime divisors. Unique factorization gives
\[
 \{n\in[A,A+L):q\nmid d_n\}
 =\bigcup_{p\mid q}\{n\in[A,A+L):p^{j_p}\nmid d_n\}.
\]
Let $h$ be the number of distinct prime divisors and put
$C_*=\max_{p\mid q}(4j_p\log p+C_p)$. The union bound and
$\rho(L)\ge1/4$ yield
\[
 \#\{A\le n<A+L:q\nmid d_n\}
 \le h\exp(C_*\rho(L))
 \le\exp\big((4\log h+C_*)\rho(L)\big).
\]
Thus $C'_q=4\log h+C_*$ suffices after taking the supremum in $A$.
For $q=1$ the exceptional set is empty and we may take $C'_1=1$.

\subsection{Uniform bounds for every positive power}\label{sec:powers}
Let $C>0$ denote either fixed constant above, and let $\varepsilon>0$.
If $\log\log(16L)\ge C/\varepsilon$, then
\[
 C\rho(L)\le\varepsilon\log(2L),\qquad
 \exp(C\rho(L))\le2^\varepsilon L^\varepsilon .
\]
Otherwise $\log(2L)<\exp(C/\varepsilon)$, and
$\log\log(16L)\ge\log\log16>0$ gives
\[
 C\rho(L)\le \frac{C\exp(C/\varepsilon)}{\log\log16}=:T .
\]
In both cases $K=2^\varepsilon\exp(T)$ gives
$\exp(C\rho(L))\le K L^\varepsilon$ for all $L\ge1$.

Apply this bound with exponent $\varepsilon/2$ and call the resulting
constant $K_0$. For any $c>0$, if $L\ge\max\{1,(K_0/c)^{2/\varepsilon}\}$,
then
\[
 \exp(C\rho(L))\le K_0L^{\varepsilon/2}\le cL^\varepsilon .
\]
The threshold is independent of $A$, so both suprema are
$o(L^\varepsilon)$. This completes the proof of
Corollary~\ref{cor:den}.\hfill$\square$

For clarity, $d$ counts base-$p$ digits. The decay of
$\log_p M_p(d)/d$ as $d\to\infty$ holds for fixed $p$.
For varying primes, \eqref{eq:prefix} keeps the factor $\log(2p)$.
In particular, if $2d\le(2p)^{409}$, the trivial bound
$\log_p M_p(d)\le d$ already implies \eqref{eq:prefix}.
The interval constant $C_p$ also depends on $p$.

\appendix
\section{Formal verification in Lean}\label{sec:lean}
\running{Formal verification}

\subsection{Statements and scope}
The ancillary file \code{HarmonicNumerators.lean} contains
the proof in Lean~4 with Mathlib~\cite{Lean,Mathlib}.
It imports only Mathlib modules. The declaration \code{Original30.H}
defines the rational sum of reciprocals over the inclusive integer
range $1,\ldots,n$. The identity \code{Original30.exact\_H} identifies
it with Mathlib's \code{harmonic}. The code tests divisibility of the
absolute value of the reduced numerator and uses the positive reduced
denominator. The predicates in \code{Original30} specify the counting
problems before the proof begins. In particular, the prefix bound
requires an actual maximizing prefix with a positive count.

The theorem \code{Original30.checked} proves the bounds and
their consequences for every positive exponent.
The theorem \code{Final30.checked} includes the constant
$409$, the sharper minimum in the proof of Theorem~\ref{thm:prefix},
the explicit interval and denominator constants, the two uniform
little-$o$ bounds and the integer consequence below. As a useful
form of the prefix estimate, let $m\ge1$ be an integer. If
$d\ge(2p)^{409m}$, then $\log(2d)\ge409m\log(2p)$.
By \eqref{eq:prefix}, $m\log_p M_p(d)\le d$, so
\[
 T_p(b,d)^m\le M_p(d)^m\le p^d\qquad(b\ge0).
\]
This is \code{Printed30.printedInteger}.

\subsection{Guide to the declarations}
The file \code{EquationIndex.lean} lists the relevant types in the
order of the numbered displays in this paper. Identifiers in the
proof file are stable across versions of the exposition, so their
numerical suffixes need not be the printed equation numbers.
We omit the namespace \code{HarmonicSubpower} below.

\paragraph{Arithmetic and scales.}
The declaration \code{missing\_power\_iff\_all} includes $n=0$
in \eqref{eq:dencrit}. The proofs \code{Lift.recover\_card} and
\code{Lift.recover\_exists} separate the residue count for general
common prefixes from the existence of a label at the first difference.
The statement \code{Printed30.eq32} allows an arbitrary fixed family
of valuations, representing infinity by \code{none}. The bound
\eqref{eq:blockloss} is proved separately in \code{loss\_135}.
The tree proof uses the full-range estimate \code{loss\_sum}.

\paragraph{Conditioning and collisions.}
The declaration \code{Printed30.eq136} uses the actual sizes of
conditional fibers for \eqref{eq:conditional}.
The proof \code{Printed30.quotient\_recovery} gives the range of $u$
and the reconstruction of the past word. The declarations
\code{Printed30.eq51} and \code{Printed30.eq52\_any} bound the mass
and handle any eligible label. The two groupings and the logarithmic
comparison are in \code{ratio\_le} and \code{shannon}.
The statements \code{Printed30.stay\_one\_iff\_words} and
\code{Printed30.reward\_zero\_iff\_words} distinguish a single node
from a whole layer. The proof \code{drift\_one} controls the shift
in \eqref{eq:shift}.

\paragraph{Summation and conclusions.}
The declarations \code{Printed30.eq137} and \code{Printed30.eq138}
give \eqref{eq:compare} and \eqref{eq:fixedv}. The two tails are
retained in \code{Printed30.eq71} and \code{Printed30.eq72}.
The statements \code{Printed30.eq74} and \code{tree\_bound} give
the coefficients in \eqref{eq:total} and the bound with $409$.
See \code{prefix\_132} and \code{maximum\_132} for the prefix and
maximum forms, \code{Printed30.printed133} and
\code{Printed30.printedDen} for the constants in the interval
estimates, and \code{Printed30.printedLittleO} for a common threshold
for both suprema.

\subsection{From finite counts to uniform estimates}\label{sec:realchecks}

The declaration \code{Reaudit.explicit\_prefix} writes the count
directly as the cardinality of a filtered set of suffixes using
Mathlib's \code{harmonic}. For every prime $p$ and depth $d\ge1$ it
produces a prefix attaining a positive maximum. It bounds the
logarithm of that maximum by the stronger minimum in the proof of
Theorem~\ref{thm:prefix} and gives the counting bound for every
prefix, including those with zero completions.

The declarations \code{Original30.I} and \code{Original30.E} count
indices in $[A,A+L)$ satisfying $p\mid u_n$ and $q\nmid d_n$,
respectively. Both are natural numbers. For any predicate on the
indices, the count takes values in $\{0,\ldots,L\}$, so its supremum
over all $A\ge0$ is attained. The theorem \code{Independent.realSup}
proves that casting this natural-number supremum to the reals gives
the supremum of the real-valued counts.

Denote the two suprema by $U_p(L)$ and $V_q(L)$. For fixed prime $p$
and integer $q\ge1$, \code{Printed30.printedLittleO} states that
\[
 \forall\varepsilon,c>0\quad\exists L_0\quad\forall L\ge L_0,\qquad
 U_p(L)\le cL^\varepsilon\quad\text{and}\quad V_q(L)\le cL^\varepsilon .
\]
In particular, $L_0$ is independent of the starting point.
The proof of \code{Independent.externalLittleO} extracts this statement
from \code{Final30.checked}, applies the supremum identity, and obtains
both assertions of Corollary~\ref{cor:den} concerning little-$o$
in Mathlib's \code{Asymptotics.IsLittleO} notation, with the limit
taken along positive integer lengths tending to infinity.

\subsection{Checks on differentiation, labels and examples}\label{sec:extra}

\paragraph{Differentiation.}
For each integer argument, \code{Reaudit.fraction\_derivative} proves
the derivative formula for one summand, and
\code{Reaudit.moment\_derivative} proves it for the finite sum. These
are ordinary real derivatives at integer points. Their values are
the images in $\mathbb R$ of the rational expressions used in
Section~\ref{sec:mom}. The $p$-adic estimates are made in $\mathbb Q$.
In particular, \code{Reaudit.omitted\_precision} gives the bound
$p^{-1-(i+1)t}$ for the $p$-adic norm of an omitted derivative term.
The polynomial estimate \code{Printed30.eq22} uses the common, weaker
precision $it$ for the value and the derivative.

\paragraph{Choice of labels.}
The main proof fixes a witness whenever the future words differ.
The theorem \code{Reaudit.any\_labels\_comparison} gives
\eqref{eq:compare} for any assignment of eligible labels to those
pairs. On coincident words we may take the cost to be zero.
The theorem \code{Reaudit.arbitrary\_costs} allows the choices in
\eqref{eq:fixedpair} to vary with the scale while keeping the pair
and the boundary fixed. The conditional equivalence in
\code{Reaudit.cost\_zero\_iff} uses $k\le s-r$ and makes no
assumption about the existence of an unequal pair with zero cost.

\paragraph{Exact examples.}
Starting from $(a_0,b_0)=(0,1)$, the recursion
\[
 (a_{n+1},b_{n+1})=((n+1)a_n+b_n,(n+1)b_n)
\]
gives $b_n>0$ and $H_n=a_n/b_n$ by \code{ExactExamples.ratio}.
The theorem \code{ExactExamples.three} verifies admissibility at
$0,2,7,22$ for $p=3$. The theorems \code{ExactExamples.seven\_a}
and \code{ExactExamples.seven\_b} verify it at $2096$ and $2390$
for $p=7$. The information calculations are in
\code{Audit47.not\_probability} and \code{Audit47.sign\_test}.
The table modulo $2401$ is independently checked by \code{examples.py}
using exact arithmetic. The general bounds do not depend on these examples.

\subsection{Reproducing the verification}\label{sec:reproduction}
The ancillary directory contains a Lake project. The toolchain is
Lean~4.33.1 and the Mathlib revision begins with
\code{0df444a360ea}. The files \code{lake-manifest.json} and
\code{versions.json} record the full revisions. The latter also
records the SHA-256 digest of the main proof file. With the pinned
dependencies available, run the following commands in the ancillary
directory to compile the file and replay it in a fresh Lean environment.
\begin{quote}
\small
\begin{verbatim}
lake env lean -s65536 -DwarningAsError=true \
  -o HarmonicNumerators.olean HarmonicNumerators.lean
export LEAN_PATH="$PWD:$LEAN_PATH"
lake env leanchecker --fresh -v HarmonicNumerators
\end{verbatim}
\end{quote}
The commands use a POSIX shell. In a new workspace, the command
\code{lake exe cache get} can first retrieve the Mathlib build cache.
The added search path lets Lean find the compiled module.
Run \code{lake env lean EquationIndex.lean} to inspect the statements
and \code{lake env lean Trace.lean} to trace dependencies.
The query \code{\#print axioms Final30.checked} reports
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The thirteen results described in Sections~\ref{sec:realchecks}
and~\ref{sec:extra} have separate axiom queries in the same file.
They include consequences and independent checks of individual steps.
The index includes both statements used in the proof of the main
theorem and statements proved separately.

\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
\paragraph{Text origin.} Primarily AI-generated. OpenAI Codex and
its language-model agents drafted and revised the English manuscript
from a Chinese version. They also searched the literature and compared
the statements in the paper with the formal declarations.

\paragraph{Mathematical development and review.}
An early review by a model agent led to the linear entropy comparison
and the treatment of stretches without branching. Further work with
these tools developed the conditional sampling and multiscale arguments
in Sections~\ref{sec:tree}--\ref{sec:sum}, searched for counterexamples,
and produced and revised the Lean proofs. A separate agent reviewed
the English proof before examining the Lean declarations.

\paragraph{Human understanding.} None. As of this version, no part of
the mathematical contribution has been both checked and understood
by a human. The reviews described above were carried out by AI agents.

\paragraph{Scope of verification.}
The Lean~4 kernel checked the formalized results, including
\code{Final30.checked}, and the proof was replayed in a fresh
environment. These checks apply to the statements encoded in Lean.
They do not establish that the exposition matches those statements
or that the results are new.

\end{document}